\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\cost}{\mathrm{cost}}
\newcommand{\Le}[1]{\ell_{#1}}
\newcommand{\Ri}[1]{r_{#1}}

\title{The Myopic Sequential Price of Stability\\ of the Multicast Game on a Ring Is $4/3$}
\hypersetup{pdftitle={The Myopic Sequential Price of Stability of the Multicast Game on a Ring Is 4/3},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In the multicast network design game on a ring, every player connects its node to a common target along one of the two paths of the ring, and the cost of each used edge is shared equally among its users. In myopic sequential play the players arrive one by one, and each takes a path that is cheapest given the players already present and keeps it. The myopic sequential price of stability compares the network reached under the best arrival order with an optimum network, in the worst case over all instances. It was known to lie between $4/3$ and $26/19\approx1.3684$ and was conjectured to be $4/3$. We prove the conjecture. For every ring, one of two explicit arrival orders reaches a network of cost at most $4/3$ times the optimum, whatever the players do in case of a tie. Together with the known lower bound, the myopic sequential price of stability is exactly $4/3$, for every tie-breaking convention. If ties are broken in the worst way, an instance attains the value $4/3$; if they are broken in the best way, $4/3$ is a supremum that no instance attains. The proof reduces the problem to five small systems of linear inequalities, each settled by explicit multipliers. The value $4/3$, for real edge costs, is also verified in Lean.
\end{abstract}

\section{Introduction}

In a network design game with equal cost sharing, every player chooses a path between its two terminals in a graph with edge costs, and the cost of an edge is divided equally among the players who use it. The quality of the networks that selfish players build is usually measured at Nash equilibria. A different question arises if the players arrive one after another and each of them, on arrival, \emph{myopically} takes a cheapest path as if nobody else would come. The resulting network depends on the order of arrival. The \emph{myopic sequential price of stability}, introduced in~\cite{src}, takes the best order: it measures what an authority can achieve that controls only the order in which the players enter, and leaves every choice of a path to the players.

We study this quantity for the multicast game on a ring, where all players share one target $t$. Every player then has only two strategies, the two paths around the ring. For this game the following was shown in~\cite{src}. The myopic sequential price of stability is at least $4/3$ and at most $26/19\approx1.3684$; the price of stability, which uses the best Nash equilibrium instead, is exactly $4/3$; and the myopic sequential price of \emph{anarchy}, which takes the worst order, is $2$. The upper bound $26/19$ is obtained from one arrival order, called $A$ below, and a three-player instance given there shows that this order alone cannot give a better bound. For that instance the order $B=(n-1,n-2,\dots,0)$ reaches an optimum network. It is also reported in~\cite{src} that the better of the two orders $A$ and $B$ stayed within $4/3$ of the optimum on all inputs that were tried, and that a check found no exception with at most $1000$ players. It is conjectured there that the myopic sequential price of stability on rings is at most $4/3$ \cite[Conjecture~5.5]{src}; a journal version is~\cite{journal}. We prove this conjecture, for these two orders and every number of players.

\begin{theorem}\label{thm:intro}
For every multicast game on a ring there is an arrival order such that every outcome of myopic sequential play in this order, with ties broken in any way, costs at most $\frac43\,\OPT$. The order can be taken to be one of the two orders $A$ and $B$ of Definition~\ref{def:AB}. Hence the myopic sequential price of stability of the multicast game on rings is exactly $4/3$, under every tie-breaking convention.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Myopic sequential price of stability on rings & Lower bound & Upper bound\\
\midrule
Previous best bound & $4/3$ \cite{src} & $26/19\approx1.3684$ \cite{src}\\
This paper & & $4/3$\\
\bottomrule
\end{tabular}
\caption{Bounds for the multicast game on a ring with equal cost sharing.}
\label{tab:bounds}
\end{table}

The lower bound is not ours: it is the two-player instance of \cite[Fig.~3]{src}, which is attributed there to~\cite{stability}. We recompute it in Section~\ref{sec:lower}. There we also answer whether the value is attained, which depends on the treatment of ties (Proposition~\ref{prop:attained}): with worst-case ties the value $4/3$ is attained, and with best-case ties every instance with $\OPT>0$ stays strictly below it.

\paragraph{Idea of the proof.}
An optimum network omits one most expensive edge $o$. In each of the two orders, the players behind $o$ do what the optimum wants, and at some point a first player deviates: player $p$ in order $A$ and player $q$ in order $B$. From then on all later players follow the deviating player, so the final network omits exactly one particular edge, edge $p$ or edge $q+1$. The excess of the better network over $\OPT$ is therefore at most the smaller of $a_o-a_p$ and $a_o-a_{q+1}$. The choices of the players near $p$ and $q$ give linear inequalities in the edge costs. What is needed is to bound the excess by $\OPT/3$ for all ring sizes and all positions of $o$, $p$ and $q$ at once. It turns out that only the difference $d=p-q$ matters, that the total cost of all edges far from $p$ can be merged into one variable, and that for $d\ge4$ a single system with seven variables suffices.

\paragraph{Scope.}
The result concerns rings, a common target and equal sharing. The order is chosen with knowledge of the instance; an order that is good for all instances at once is not claimed. The order $A$ is used in~\cite{src} together with the same orientation of the ring, and the order $B$ is the second order considered there. To our knowledge, no proof of the bound $4/3$ was known before.

\section{Model}\label{sec:model}

\paragraph{The ring.}
We use the model of~\cite{src}. A ring has a target $t$ and $n\ge1$ further nodes $0,1,\dots,n-1$ in counter-clockwise order, with one player at each of them. Edge $0$ joins $t$ and node $0$, edge $k$ joins nodes $k-1$ and $k$ for $1\le k\le n-1$, and edge $n$ joins node $n-1$ and $t$. So player $i$ sits between edges $i$ and $i+1$. Edge $k$ has a real cost $a_k\ge0$; zero costs are allowed. (For $n=1$ the two edges are parallel.) Player $i$ has two strategies: the \emph{left} path with edges $0,\dots,i$, and the \emph{right} path with edges $i+1,\dots,n$.

\paragraph{Costs.}
Given the choices of a set of players, an edge is \emph{used} if it lies on the path of at least one of them. Each used edge $k$ costs its users $a_k/u$ each, where $u$ is the number of users. The cost of a network is the sum of the costs of the used edges. Put $T=\sum_{k=0}^na_k$.

\begin{lemma}\label{lem:opt}
Let $a_o=\max_ka_k$. The minimum cost of a network in which every player is connected to $t$ is $\OPT=T-a_o$.
\end{lemma}
\begin{proof}
If players $0,\dots,o-1$ go left and players $o,\dots,n-1$ go right, then edge $o$ is unused, so the cost is at most $T-a_o$. Conversely, suppose that two edges $k_1<k_2$ are unused. The left path of player $k_1$ contains edge $k_1$ and its right path contains edge $k_2$, so this player has no path, a contradiction. Hence at most one edge is unused, and every network costs at least $T-a_o$.
\end{proof}

\paragraph{Myopic sequential play.}
Let $\pi$ be a permutation of the players. They arrive in the order $\pi$. An arriving player sees the ring, all edge costs and the paths of the players that arrived before it. It compares the cost of its two paths in the game whose players are those already present and itself: on an edge with $u$ earlier users its share is $a_k/(u+1)$. It takes a path of minimum cost and never changes it. If both paths cost the same, either choice is allowed. An \emph{outcome} of $\pi$ is a vector of choices that can arise in this way; without ties there is exactly one.

This is the definition of~\cite{src}, where player $\pi(i)$ chooses a best response in the game induced by the first $i$ players $\pi(1),\dots,\pi(i)$. How ties are broken is not specified there. We therefore define a pessimistic and an optimistic version:
\[
\mathrm{PoS}^{+}=\sup_{I}\ \min_{\pi}\ \max_{c}\ \frac{\cost(c)}{\OPT(I)},\qquad
\mathrm{PoS}^{-}=\sup_{I}\ \min_{\pi}\ \min_{c}\ \frac{\cost(c)}{\OPT(I)},
\]
where $I$ ranges over all instances with $\OPT(I)>0$, $\pi$ over all orders and $c$ over the outcomes of $\pi$. Every tie-breaking convention gives a value between $\mathrm{PoS}^-$ and $\mathrm{PoS}^+$. We show that both equal $4/3$. For instances with $\OPT=0$ the ratio is not defined, but Theorem~\ref{thm:main} covers them as well: one of the two orders then always reaches a network of cost $0$.

\paragraph{Order and information.}
The permutation is chosen by somebody who knows the instance, and it is fixed before the first arrival. The players do not use their knowledge of the order, and they do not anticipate later arrivals.

\paragraph{Related notions.}
The myopic sequential price of \emph{anarchy} is defined in the same way with the worst order in place of the best. The price of anarchy and the price of stability compare Nash equilibria with the optimum. The outcomes studied here are in general not Nash equilibria, as noted in~\cite{src}, since an early player may regret its choice later. The term \emph{sequential price of anarchy}, without ``myopic'', is used in the literature for a different concept, in which the players also decide one after another but an outcome is judged by an equilibrium condition; the distinction is made in~\cite[Section~2]{src}. None of these notions is treated here.

\paragraph{Several players at a node, and nodes without players.}
Assuming exactly one player at every node except $t$ is no restriction. In~\cite{src} this is achieved by two operations, which are stated there to preserve the optimum and the Nash equilibria. They also preserve myopic sequential play.

\begin{lemma}\label{lem:reduce}
Consider a ring with any number of players at each node other than $t$, with at least one player in total. Replace a node with $l>1$ players by a path of $l$ nodes with one player each and $l-1$ edges of cost $0$, and replace a node without players, whose two edges cost $c$ and $c'$, by a single edge of cost $c+c'$. If each player keeps its choice of direction, the outcomes of every arrival order, their costs and $\OPT$ stay the same.
\end{lemma}
\begin{proof}
In both rings a strategy is a direction. An edge of cost $0$ contributes $0$ to the cost of every path and every network. The two edges at a node without players always have the same users, so their two shares add up to the share of the merged edge, and either both are used or neither is. Hence, for the same choices of the earlier players, an arriving player faces the same two costs in both rings. By induction over the arrivals the outcomes agree, and so do the network costs. The optimum is the minimum network cost over all choices of directions, so it agrees too.
\end{proof}

A player located at $t$ pays nothing and uses no edge, so it can be dropped.

\section{Two arrival orders}\label{sec:orders}

\begin{definition}\label{def:AB}
Let $o$ be an edge of maximum cost; if there are several, fix any one of them. The ring is \emph{oriented} (with respect to $o$) if
\begin{equation}\label{eq:orient}
\sum_{k>o}a_k\ \le\ \sum_{k<o}a_k .
\end{equation}
For an oriented ring let
\[
A=(n-1,n-2,\dots,o,\ 0,1,\dots,o-1),\qquad B=(n-1,n-2,\dots,0).
\]
If \eqref{eq:orient} fails, read the ring clockwise: edge $k$ becomes edge $n-k$, player $i$ becomes player $n-1-i$, left and right are exchanged, and edge $o$ becomes edge $n-o$. Then \eqref{eq:orient} holds, and $A$ and $B$ are the orders defined in the reflected ring.
\end{definition}

The reflection changes only names, so it preserves outcomes, costs and $\OPT$. We assume from now on that the ring is oriented.

\begin{theorem}\label{thm:main}
Let the ring be oriented with respect to an edge $o$ of maximum cost. For every outcome $c_A$ of $A$ and every outcome $c_B$ of $B$,
\[
\min\{\cost(c_A),\cost(c_B)\}\ \le\ \tfrac43\,\OPT .
\]
Consequently, all outcomes of $A$ or all outcomes of $B$ cost at most $\frac43\OPT$.
\end{theorem}

The second sentence follows from the first: if some outcome $c_A$ of $A$ costs more than $\frac43\OPT$, then every outcome $c_B$ of $B$ costs at most $\frac43\OPT$. Since an order can be chosen before the ties are resolved, this gives $\mathrm{PoS}^+\le4/3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,
  nd/.style={circle,draw,fill=white,inner sep=0pt,minimum size=5.2mm},
  used/.style={line width=0.9pt},
  unused/.style={line width=0.9pt,dashed,black!55},
  arr/.style={->,>=stealth,line width=0.7pt},
  ord/.style={font=\scriptsize}]
\begin{scope}
\def\R{1.75}
\draw[used] (0,0) circle (\R);
\draw[white,line width=2.2pt] (270:\R) arc (270:306:\R);
\draw[unused] (270:\R) arc (270:306:\R);
\node[nd] at (90:\R) {$t$};
\node[nd] at (126:\R) {$0$};
\node[nd] at (162:\R) {$1$};
\node[nd,minimum size=6.6mm] at (270:\R) {\tiny$o{-}1$};
\node[nd] at (306:\R) {$o$};
\node[nd,minimum size=6.6mm] at (54:\R) {\tiny$n{-}1$};
\node at (108:\R+0.27) {$a_0$};
\node at (144:\R+0.27) {$a_1$};
\node at (288:\R+0.27) {$a_o$};
\node at (72:\R+0.27) {$a_n$};
\draw[arr] (46:1.28) arc (46:-54:1.28);
\node[ord] at (4:0.96) {$A_1$};
\draw[arr] (126:1.28) arc (126:262:1.28);
\node[ord] at (192:0.96) {$A_2$};
\draw[arr,densely dotted] (54:0.6) arc (54:-234:0.6);
\node[ord] at (0,0) {$B$};
\node at (0,-2.5) {(a) the two orders};
\end{scope}
\begin{scope}[xshift=5.3cm]
\def\R{1.45}
\draw[used] (0,0) circle (\R);
\draw[white,line width=2.2pt] (270:\R) arc (270:360:\R);
\draw[unused] (270:\R) arc (270:360:\R);
\node[nd] at (90:\R) {$t$};
\node[nd] at (180:\R) {$0$};
\node[nd] at (270:\R) {$1$};
\node[nd] at (0:\R) {$2$};
\node at (135:\R+0.24) {$8$};
\node at (225:\R+0.24) {$5$};
\node at (315:\R+0.24) {$4$};
\node at (45:\R+0.24) {$9$};
\draw[arr] (176:1.08) arc (176:108:1.08);
\node[ord] at (180:\R+0.52) {1st};
\draw[arr] (262:0.72) arc (262:112:0.72);
\node[ord] at (270:\R+0.42) {2nd};
\draw[arr] (4:1.08) arc (4:72:1.08);
\node[ord] at (0:\R+0.52) {3rd};
\node at (0,-2.5) {(b) $A=(0,1,2)$, cost $22$};
\end{scope}
\begin{scope}[xshift=10.6cm]
\def\R{1.45}
\draw[used] (0,0) circle (\R);
\draw[white,line width=2.2pt] (180:\R) arc (180:270:\R);
\draw[unused] (180:\R) arc (180:270:\R);
\node[nd] at (90:\R) {$t$};
\node[nd] at (180:\R) {$0$};
\node[nd] at (270:\R) {$1$};
\node[nd] at (0:\R) {$2$};
\node at (135:\R+0.24) {$8$};
\node at (225:\R+0.24) {$5$};
\node at (315:\R+0.24) {$4$};
\node at (45:\R+0.24) {$9$};
\draw[arr] (176:1.08) arc (176:108:1.08);
\node[ord] at (180:\R+0.52) {3rd};
\draw[arr] (-82:0.72) arc (-82:68:0.72);
\node[ord] at (270:\R+0.42) {2nd};
\draw[arr] (4:1.08) arc (4:72:1.08);
\node[ord] at (0:\R+0.52) {1st};
\node at (0,-2.5) {(c) $B=(2,1,0)$, cost $21$};
\end{scope}
\end{tikzpicture}
\caption{(a) The ring and the two arrival orders. In order $A$ the players arrive along the arrow $A_1$, from $n-1$ down to $o$, and then along $A_2$, from $0$ up to $o-1$. In order $B$ they arrive along the dotted arrow, from $n-1$ down to $0$. The dashed edge $o$ is omitted by an optimum network. (b), (c) The ring of Example~\ref{ex:small} with edge costs $8,5,4,9$. The arrows show the path that each player takes, the labels show the order of arrival, and the dashed edge is unused at the end.}
\label{fig:ring}
\end{figure}

\subsection{The structure of the two outcomes}

Assume $a_o>0$; otherwise all costs are $0$ and there is nothing to prove. Write
\[
s=a_o,\qquad S_j=\sum_{k=0}^ja_k\ \ (S_j=0\text{ for }j<0),\qquad W=\sum_{k=o+1}^n\frac{a_k}{k-o+1},
\]
and for an arriving player $i$ let $\Le i$ and $\Ri i$ be the cost of its left and right path at its arrival.

\begin{lemma}\label{lem:tail}
In every outcome of $A$ and of $B$, the players $o,\dots,n-1$ go right.
\end{lemma}
\begin{proof}
In both orders these players come first, in the order $n-1,\dots,o$. Let $i\ge o$ and suppose that all players $i+1,\dots,n-1$ went right. They use none of the edges $0,\dots,i$, so $\Le i=S_i\ge S_{o-1}+s$. On the other side, $\Ri i\le\sum_{k>i}a_k\le\sum_{k>o}a_k\le S_{o-1}$ by \eqref{eq:orient}. Since $s>0$, $\Ri i<\Le i$.
\end{proof}

\begin{lemma}[Order $A$]\label{lem:A}
Consider an outcome of $A$. If no player of $0,\dots,o-1$ goes right, its cost is at most $\OPT$. Otherwise let $p$ be the smallest player in $\{0,\dots,o-1\}$ that goes right. Then all players $p,\dots,o-1$ go right, edge $p$ is unused, and the cost is at most $T-a_p=\OPT+s-a_p$. Moreover,
\begin{align}
\sum_{k=p+1}^{o}a_k+W&\ \le\ \sum_{k=0}^{p}\frac{a_k}{p-k+1},\label{eq:Ap}\\
\sum_{k=0}^{p-1}\frac{a_k}{p-k}&\ \le\ \sum_{k=p}^{o}a_k+W\qquad\text{if }p\ge1.\label{eq:AL}
\end{align}
\end{lemma}
\begin{proof}
Let $r<o$ and suppose that players $0,\dots,r-1$ went left. When $r$ arrives, the players present are $0,\dots,r-1$, all on the left, and $o,\dots,n-1$, all on the right by Lemma~\ref{lem:tail}. Edge $k\le r$ is used by the players $k,\dots,r-1$, which are $r-k$ many. The edges $r+1,\dots,o$ are unused. Edge $k>o$ is used by the players $o,\dots,k-1$, which are $k-o$ many. Hence
\begin{equation}\label{eq:costA}
\Le r=\sum_{k=0}^{r}\frac{a_k}{r-k+1},\qquad \Ri r=\sum_{k=r+1}^{o}a_k+W .
\end{equation}
If no player below $o$ goes right, then edge $o$ is unused and the cost is at most $T-s=\OPT$. Otherwise, \eqref{eq:Ap} is $\Ri p\le\Le p$, and \eqref{eq:AL} is $\Le{p-1}\le\Ri{p-1}$, since player $p-1$ went left.

Let $p<j<o$ and suppose that $p,\dots,j-1$ went right. At the arrival of $j$, every edge $k\le p$ has the same users as at the arrival of $p$, since $p,\dots,j-1$ do not use it. Dropping the edges $p+1,\dots,j$ gives $\Le j\ge\Le p$. Every edge $k>j$ has all users that it had at the arrival of $p$, and in addition player $p$. So each share on the edges $j+1,\dots,n$ is at most the share at the arrival of $p$, and it is strictly smaller on edge $o$, because $s>0$. Hence $\Ri j<\Ri p\le\Le p\le\Le j$, and $j$ goes right, with no tie. By induction all of $p,\dots,o-1$ go right. The players below $p$ use only edges below $p$, and the players from $p$ on use only edges above $p$, so edge $p$ is unused.
\end{proof}

\begin{lemma}[Order $B$]\label{lem:B}
Consider an outcome of $B$. Let $q$ be the largest player in $\{0,\dots,o-1\}$ that goes left, and put $q=-1$ if there is none. Then all players $0,\dots,q$ go left, edge $q+1$ is unused, and the cost is at most $T-a_{q+1}=\OPT+s-a_{q+1}$. Moreover,
\begin{align}
S_q&\ \le\ \sum_{k=q+1}^{n}\frac{a_k}{k-q}\qquad\text{if }q\ge0,\label{eq:Bq}\\
\sum_{k=j+1}^{n}\frac{a_k}{k-j}&\ \le\ S_j\qquad\text{for all }j\text{ with }q<j<o.\label{eq:BR}
\end{align}
\end{lemma}
\begin{proof}
Let $j<o$ and suppose that all players above $j$ went right. When $j$ arrives, the edges $0,\dots,j$ are unused, and edge $k>j$ is used by the players $j+1,\dots,k-1$, which are $k-j-1$ many. So
\begin{equation}\label{eq:costB}
\Le j=S_j,\qquad \Ri j=\sum_{k=j+1}^n\frac{a_k}{k-j}.
\end{equation}
By Lemma~\ref{lem:tail} and the choice of $q$, this applies to every $j$ with $\max(q,0)\le j<o$. This gives \eqref{eq:Bq} for $q$, which went left, and \eqref{eq:BR} for the players that went right.

Let $0\le j<q$ and suppose that $q,q-1,\dots,j+1$ went left. At the arrival of $j$, every edge $k>q$ has the same users as at the arrival of $q$, so $\Ri j\ge\Ri q\ge\Le q=S_q\ge S_j$. Every edge $k\le j$ is used by player $q$, so its share for $j$ is at most $a_k/2$, and $\Le j\le S_j/2$. If $S_j>0$, then $\Le j<S_j\le\Ri j$. If $S_j=0$, then $\Le j=0$, while $\Ri j>0$ because the right path of $j$ contains edge $o$ with $s>0$. In both cases $j$ goes left, with no tie. By induction all of $0,\dots,q$ go left. They use only edges up to $q$, and all other players use only edges from $q+2$ on, so edge $q+1$ is unused. This also holds for $q=-1$, where all players go right and edge $0$ is unused.
\end{proof}

Note that $q+1\le o\le n$, so edge $q+1$ exists. If $q=o-1$, then edge $o$ itself is unused and the cost of $B$ is at most $\OPT$.

\subsection{Reduction to linear inequalities}

If no player below $o$ goes right in $A$, then $\cost(c_A)\le\OPT$. If $p=0$, then \eqref{eq:Ap} reads $a_1+\dots+a_o+W\le a_0$, so $s\le a_0$ and again $\cost(c_A)\le\OPT$. Let therefore $p\ge1$. By Lemmas~\ref{lem:A} and~\ref{lem:B}, Theorem~\ref{thm:main} follows once we show that
\begin{equation}\label{eq:goal}
z:=\min\{\,s-a_p,\ s-a_{q+1}\,\}\ \le\ \tfrac13\,\OPT .
\end{equation}
We write $\Omega=\OPT$. We do not divide by $\Omega$, so that $\Omega=0$ is allowed. The following facts are used.
\begin{itemize}
\item By definition, $z\le s-a_p$ and $z\le s-a_{q+1}$. Also $a_k\le s$ for all $k$.
\item Since $p<o$, the edges $0,\dots,p$ do not include $o$, so
\begin{equation}\label{eq:mass}
S_p\le\Omega .
\end{equation}
\item The edges after $j$ have total cost $T-S_j=\Omega+s-S_j$.
\item The left side of \eqref{eq:Ap} contains the term $a_o$, since $p<o$, and all its terms are nonnegative. So
\begin{equation}\label{eq:Ap2}
s\ \le\ \sum_{k=0}^{p}\frac{a_k}{p-k+1}.
\end{equation}
\item Since $W\le\sum_{k>o}a_k$, the right side of \eqref{eq:AL} is at most $T-S_{p-1}$. So
\begin{equation}\label{eq:AL2}
\sum_{k=0}^{p-1}\frac{a_k}{p-k}+S_{p-1}\ \le\ \Omega+s .
\end{equation}
\end{itemize}
We distinguish five cases by $d=p-q$. In each case we state a few inequalities with a multiplier for each. Adding them with these multipliers gives the bound, and we display the result of the addition after cancelling equal terms.

\subsection{The five cases}

Throughout, $x=a_p$.

\paragraph{Case $d\le0$, that is $q\ge p\ge1$.}
Let $P=S_{p-1}$ and $y=a_{q+1}$. In \eqref{eq:Ap2} the coefficients of $a_0,\dots,a_{p-1}$ are at most $\frac12$. In \eqref{eq:Bq} the first term is $y$ and all later coefficients are at most $\frac12$, so $S_q\le y+\frac12(\Omega+s-S_q-y)$, that is $3S_q\le y+s+\Omega$; and $S_q\ge S_p=x+P$. Thus
\begin{align*}
s&\le x+\tfrac12P &&\text{multiplier }\tfrac65,\\
3x+3P&\le y+s+\Omega &&\text{multiplier }\tfrac15,\\
z&\le s-x &&\text{multiplier }\tfrac35,\\
z&\le s-y &&\text{multiplier }\tfrac25.
\end{align*}
The sum is
\[
\tfrac65s+\tfrac35x+\tfrac35P+z\ \le\ \big(\tfrac65-\tfrac35\big)x+\tfrac35P+\big(\tfrac15-\tfrac25\big)y+\big(\tfrac15+\tfrac35+\tfrac25\big)s+\tfrac15\Omega ,
\]
so $z\le\frac15\Omega-\frac15y\le\frac15\Omega$.

\paragraph{Case $d=1$, that is $q=p-1\ge0$.}
Now $a_{q+1}=a_p=x$. Let $P=S_{p-1}=S_q$. As before, \eqref{eq:Bq} gives $P\le x+\frac12(\Omega+s-P-x)$. Thus
\begin{align*}
s&\le x+\tfrac12P &&\text{multiplier }\tfrac{10}9,\\
3P&\le x+s+\Omega &&\text{multiplier }\tfrac19,\\
x+P&\le\Omega &&\text{multiplier }\tfrac29,\\
z&\le s-x &&\text{multiplier }1.
\end{align*}
The sum is
\[
\tfrac{10}9s+\tfrac29x+\tfrac59P+z\ \le\ \big(\tfrac{10}9+\tfrac19-1\big)x+\tfrac59P+\big(\tfrac19+1\big)s+\tfrac39\Omega ,
\]
so $z\le\frac13\Omega$.

\paragraph{Case $d=2$, that is $q=p-2\ge-1$.}
Let $y=a_{p-1}=a_{q+1}$ and $U=S_{p-2}$. In \eqref{eq:Ap2} the coefficients of $a_0,\dots,a_{p-2}$ are at most $\frac13$. Thus
\begin{align*}
s&\le x+\tfrac12y+\tfrac13U &&\text{multiplier }1,\\
x+y+U&\le\Omega &&\text{multiplier }\tfrac13,\\
z&\le s-x &&\text{multiplier }\tfrac23,\\
z&\le s-y &&\text{multiplier }\tfrac13.
\end{align*}
The sum is
\[
s+\tfrac13(x+y+U)+z\ \le\ \big(1-\tfrac23\big)x+\big(\tfrac12-\tfrac13\big)y+\tfrac13U+s+\tfrac13\Omega ,
\]
so $z\le\frac13\Omega-\frac16y\le\frac13\Omega$. This covers $q=-1$ as well, where $p=1$ and $U=0$.

\paragraph{Case $d=3$, that is $q=p-3\ge-1$.}
Let $y=a_{p-1}$, $w=a_{p-2}=a_{q+1}$, $c=a_{p-3}=a_q$ and $U=S_{p-4}$; if $q=-1$, put $c=0$, and then $U=0$ too. In \eqref{eq:Ap2} the coefficients of the edges up to $p-4$ are at most $\frac15$. In \eqref{eq:AL2} we have $S_{p-1}=U+c+w+y$, and we drop the edges up to $p-4$ from the first sum. Finally, $q<p-2<o$, so \eqref{eq:BR} holds for $j=p-2$; we keep only the terms $k=p-1$ and $k=p$ of its left side. Thus
\begin{align*}
s&\le x+\tfrac12y+\tfrac13w+\tfrac14c+\tfrac15U &&\text{multiplier }\tfrac{768}{666},\\
2y+\tfrac32w+\tfrac43c+U&\le\Omega+s &&\text{multiplier }\tfrac{102}{666},\\
y+\tfrac12x&\le w+c+U &&\text{multiplier }\tfrac{62}{666},\\
x+y+w+c+U&\le\Omega &&\text{multiplier }\tfrac{118}{666},\\
z&\le s-x &&\text{multiplier }\tfrac{619}{666},\\
z&\le s-w &&\text{multiplier }\tfrac{47}{666}.
\end{align*}
Multiplied by $666$, the sum of the left sides is
\[
768\,s+149\,x+384\,y+271\,w+254\,c+220\,U+666\,z ,
\]
and the sum of the right sides is
\[
768\,s+149\,x+384\,y+271\,w+254\,c+215.6\,U+220\,\Omega .
\]
Since $U\ge0$, $z\le\frac{220}{666}\Omega=\frac{110}{333}\Omega<\frac13\Omega$.

\paragraph{Case $d\ge4$.}
Here $p\ge q+4\ge3$. Let $y=a_{p-1}$, $w=a_{p-2}$, $c=a_{p-3}$ and $V=S_{p-4}$. Inequalities \eqref{eq:Ap2} and \eqref{eq:AL2} are weakened as in the case $d=3$. Since $q<p-3<p-2<o$, \eqref{eq:BR} holds for $j=p-2$ and for $j=p-3$; we keep only the terms with $k\le p$ on its left side. Thus
\begin{align*}
s&\le x+\tfrac12y+\tfrac13w+\tfrac14c+\tfrac15V &&\text{multiplier }\tfrac{10080}{8461},\\
2y+\tfrac32w+\tfrac43c+V&\le\Omega+s &&\text{multiplier }\tfrac{1512}{8461},\\
y+\tfrac12x&\le w+c+V &&\text{multiplier }\tfrac{482}{8461},\\
w+\tfrac12y+\tfrac13x&\le c+V &&\text{multiplier }\tfrac{294}{8461},\\
y&\le s &&\text{multiplier }\tfrac{107}{8461},\\
x+y+w+c+V&\le\Omega &&\text{multiplier }\tfrac{1280}{8461},\\
z&\le s-x &&\text{multiplier }1.
\end{align*}
Multiplied by $8461$, the sum of the left sides is
\[
10080\,s+1619\,x+5040\,y+3842\,w+3296\,c+2792\,V+8461\,z ,
\]
and the sum of the right sides is
\[
10080\,s+1619\,x+5040\,y+3842\,w+3296\,c+2792\,V+2792\,\Omega .
\]
Hence $z\le\frac{2792}{8461}\Omega<\frac13\Omega$, because $3\cdot2792=8376<8461$.

\medskip
The five cases cover all values of $d$, which proves \eqref{eq:goal} and Theorem~\ref{thm:main}.\qed

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Case & Players whose choices are used & Bound on $z/\OPT$\\
\midrule
$d\le0$ & $p$ in $A$; $q$ in $B$ & $1/5$\\
$d=1$ & $p$ in $A$; $q$ in $B$ & $1/3$\\
$d=2$ & $p$ in $A$ & $1/3$\\
$d=3$ & $p,\,p-1$ in $A$; $p-2$ in $B$ & $110/333\approx0.3303$\\
$d\ge4$ & $p,\,p-1$ in $A$; $p-2,\,p-3$ in $B$ & $2792/8461\approx0.3300$\\
\bottomrule
\end{tabular}
\caption{The five cases, for $\OPT>0$, with $d=p-q$.}
\label{tab:cases}
\end{table}

\begin{remark}\label{rem:d2}
The bound in the case $d=2$ can be lowered. If $q=-1$, then $U=0$, and the inequalities $s\le x+\frac12y$, $x+y\le\Omega$, $z\le s-x$ and $z\le s-y$ with multipliers $1,\frac14,\frac34,\frac14$ give $z\le\frac14\Omega$. If $q\ge0$, then \eqref{eq:Bq} gives $U\le y+\frac12x+\frac13(\Omega+s-U-x-y)$, that is $4U\le2y+\frac12x+s+\Omega$. This inequality with multiplier $\frac1{68}$, together with the four inequalities of the case $d=2$ with multipliers $\frac{69}{68},\frac{19}{68},\frac{101}{136},\frac{35}{136}$ in the order listed there, gives $z\le\frac5{17}\Omega$. So an instance in which both orders have an outcome of cost more than $(1+\frac{110}{333})\OPT$ must have $q=p-1$ for these outcomes: both networks then omit the same edge.
\end{remark}

\subsection{Proof of the upper bound in Theorem~\ref{thm:intro}}

By Lemma~\ref{lem:reduce} we may assume one player at each node other than $t$, and by reflection that the ring is oriented. Theorem~\ref{thm:main} then gives the first two sentences of Theorem~\ref{thm:intro}, and $\mathrm{PoS}^-\le\mathrm{PoS}^+\le4/3$. Small rings need no separate treatment: the argument holds for every $n\ge1$. For $n=1$ the single player takes a cheaper edge, and the ratio is $1$ whenever $\OPT>0$. If $\OPT=0$ and $s>0$, then all edges except $o$ cost $0$; every player $i<o$ has $\Le i=0<\Ri i$ in $A$, so $A$ always reaches cost $0$.\qed

\section{The lower bound, and whether it is attained}\label{sec:lower}

The following instance is from~\cite[Fig.~3]{src}. We include the computation for completeness.

\begin{proposition}[\cite{src}]\label{prop:lower}
Let $0<\eps<\frac13$, $n=2$ and $(a_0,a_1,a_2)=(\frac23,\frac13+\eps,\frac23)$. Then $\OPT=1+\eps$, and in both arrival orders the only outcome costs $\frac43$. So the ratio is $\frac4{3(1+\eps)}$, and $\mathrm{PoS}^-\ge\frac43$.
\end{proposition}
\begin{proof}
The maximum edge cost is $\frac23$, so $\OPT=\frac53+\eps-\frac23=1+\eps$. Let player $0$ arrive first. Its left path costs $\frac23$ and its right path costs $\frac13+\eps+\frac23=1+\eps$, so it goes left. Player $1$ then pays $\frac23$ on the right, and $\frac13+\eps+\frac12\cdot\frac23=\frac23+\eps$ on the left. So it goes right. The network consists of the edges $0$ and $2$ and costs $\frac43$. The instance is symmetric, so the order $(1,0)$ gives the same network. There are no ties. Let $\eps\to0$.
\end{proof}

The same ratio occurs for every $n\ge2$. Add $n-2$ players $2,\dots,n-1$ between edge $2$ and $t$, with $a_3=\dots=a_n=0$. Each of them has a right path of cost $0$ and a left path that contains edge $0$ and therefore has positive cost, so it goes right, uses only edges of cost $0$ and does not affect the players $0$ and $1$.

Theorem~\ref{thm:main} and Proposition~\ref{prop:lower} give $\mathrm{PoS}^-=\mathrm{PoS}^+=\frac43$, which completes the proof of Theorem~\ref{thm:intro}. The next statement says when the supremum is a maximum.

\begin{proposition}\label{prop:attained}
\begin{enumerate}
\item[(a)] For $(a_0,a_1,a_2)=(\frac23,\frac13,\frac23)$ we have $\OPT=1$, and each of the two arrival orders has an outcome of cost $\frac43$ and an outcome of cost $1$. So the supremum in $\mathrm{PoS}^+$ is attained.
\item[(b)] Every instance with $\OPT>0$ has an arrival order with an outcome of cost strictly less than $\frac43\OPT$. So the supremum in $\mathrm{PoS}^-$ is not attained. More precisely, in an oriented ring with $\OPT>0$, let $c_A$ be the outcome of $A$ in which every tie is broken to the left, and let $c_B$ be any outcome of $B$. Then $\min\{\cost(c_A),\cost(c_B)\}<\frac43\OPT$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) This is the computation above with $\eps=0$. The first player has costs $\frac23$ and $1$ and takes its direct edge. The second player has cost $\frac23$ on both sides. If it takes its direct edge, the cost is $\frac43$; otherwise the network consists of the edge of cost $\frac13$ and one edge of cost $\frac23$.

(b) If no player below $o$ goes right in $c_A$, then $\cost(c_A)\le\OPT<\frac43\OPT$. Otherwise player $p$ went right although ties are broken to the left, so $\Ri p<\Le p$, and \eqref{eq:Ap} and \eqref{eq:Ap2} are strict. If $p=0$, this says $s<a_0$, which is impossible. If $p\ge1$, then \eqref{eq:Ap2} is the first inequality in each of the five cases, where it has a positive multiplier. So the inequality obtained for $z$ is strict in each case, $z<\frac13\OPT$, and Lemmas~\ref{lem:A} and~\ref{lem:B} give the claim. For a general instance, use Lemma~\ref{lem:reduce} and the reflection.
\end{proof}

\section{A worked example}\label{sec:example}

\begin{example}\label{ex:small}
Let $n=3$ and $(a_0,a_1,a_2,a_3)=(8,5,4,9)$. Then $T=26$, the most expensive edge is $o=3$, $\OPT=17$, and the ring is oriented because $0\le17$. Figure~\ref{fig:ring} shows both orders. The costs at each arrival are as follows.
\begin{center}
\begin{tabular}{llll}
\toprule
Order & Player & Left path & Right path\\
\midrule
$A$ & $0$ & $8$ & $5+4+9=18$\\
 & $1$ & $5+\frac82=9$ & $4+9=13$\\
 & $2$ & $4+\frac52+\frac83=\frac{55}6\approx9.17$ & $9$\\
\midrule
$B$ & $2$ & $4+5+8=17$ & $9$\\
 & $1$ & $5+8=13$ & $4+\frac92=8.5$\\
 & $0$ & $8$ & $5+\frac42+\frac93=10$\\
\bottomrule
\end{tabular}
\end{center}
In $A$, players $0$ and $1$ go left and player $2$ goes right. So $p=2$, edge $2$ is unused and the network costs $26-4=22$. In $B$, players $2$ and $1$ go right and player $0$ goes left. So $q=0$, edge $1$ is unused and the network costs $26-5=21$. Here $d=2$ and $z=\min\{9-4,\,9-5\}=4$, which is below $\frac5{17}\OPT=5$. The better order reaches $\frac{21}{17}\approx1.235$ times the optimum, and the other one $\frac{22}{17}\approx1.294$.
\end{example}

\begin{example}\label{ex:26}
The instance $(6,10,3,10)$, which is the one from~\cite{src} multiplied by $19$, shows why two orders are used and what ties do. Here $\OPT=19$, and the edges $1$ and $3$ both have maximum cost. With $o=3$ the ring is oriented, and $A=(0,1,2)$. Player $0$ goes left, with costs $6$ and $23$. Player $1$ has cost $10+\frac62=13$ on the left and $3+10=13$ on the right. If it goes left, player $2$ has cost $3+\frac{10}2+\frac63=10$ on the left and $10$ on the right. If player $2$ then goes right, the cost is $29-3=26$, which is $\frac{26}{19}\OPT$; in the other outcomes it is $19$. Order $B=(2,1,0)$ has no ties and reaches cost $19$. With $o=1$ the ring has to be reflected; it becomes $(10,3,10,6)$ with $o=2$, and $A=(2,0,1)$ reaches cost $19$.
\end{example}

\section{Formal verification and numerical checks}\label{sec:lean}

\paragraph{What is checked in Lean.}
There are two Lean~4 proofs. The first one follows Section~\ref{sec:orders} and verifies the upper bound for rational costs (version 4.36.0-rc1) with Mathlib at revision \texttt{d875a8de5222}. The files are in the folder \texttt{laif/ring-multicast-sequential-pos} of \url{https://github.com/ssenge/LAIF}. They contain no unproved assumption, and the theorems depend only on the standard axioms of Lean (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The game is defined there as in Section~\ref{sec:model}, for one player per node and edge costs in $\mathbb Q$: left and right paths, the share $a_k/(u+1)$ of a newcomer, the players present at each arrival, and the predicate \texttt{Myopic}, which says that every player has chosen a path that costs at most as much as the other one at its arrival. Both choices are allowed in a tie. The main statements are the following.
\begin{itemize}
\item \texttt{two\_orders}: in an oriented ring, for every outcome of $A$ and every outcome of $B$, $3\min\{\cost(c_A),\cost(c_B)\}\le4\,\OPT$, where $\OPT$ is written as $\sum_{k\ne o}a_k$. This is Theorem~\ref{thm:main} for rational costs.
\item \texttt{netCost\_ge}: every network costs at least $T-a_o$. This is the lower bound in Lemma~\ref{lem:opt}.
\item \texttt{exists\_myopic}: every order has at least one outcome.
\item \texttt{sequential\_pos}: for every ring, without the assumption \eqref{eq:orient}, there is an arrival order that has an outcome and all of whose outcomes cost at most $\frac43$ of the cost of every network. The reflection is part of the proof.
\item \texttt{order\_matters}: the instance $(6,10,3,10)$ with the order $(0,1,2)$ has an outcome of cost $26$, while another network costs $19$. So the bound does not hold for every order.
\end{itemize}
The steps of Section~\ref{sec:orders} are separate lemmas: Lemma~\ref{lem:tail} is \texttt{right\_of\_ge}, Lemma~\ref{lem:A} is \texttt{A\_mid}, \texttt{A\_unused}, \texttt{A\_unused\_o} and \texttt{costs\_A}, and Lemma~\ref{lem:B} is \texttt{B\_low}, \texttt{B\_unused}, \texttt{B\_unused\_none} and \texttt{costs\_B}. For the five cases, the theorems that start from the choices of the players state the bound $\OPT/5$ for $d\le0$ and $\OPT/3$ otherwise. The values $\frac{110}{333}$, $\frac{2792}{8461}$ and $\frac5{17}$ are verified there for the systems of linear inequalities, normalized to $\OPT=1$.

The second proof is part of the public library \texttt{cslib-frontier}\footnote{\url{https://github.com/cslib-community/cslib-frontier}, files \texttt{RingMulticast.lean} and \texttt{RingMulticastPoS.lean} in \texttt{CslibFrontier/GameTheory/NetworkFormation}, namespace \texttt{RingMulticast}.}. It treats real costs and both bounds, for one player per node:
\begin{itemize}
\item \texttt{exists\_forall\_isMyopicOutcome\_mul\_lt}: for every $r<\frac43$ there is a ring with two players and positive costs in which every outcome of every order costs more than $r$ times some network. This is Proposition~\ref{prop:lower}.
\item \texttt{isLeast\_four\_thirds}: $\frac43$ is the least factor $r$ such that every ring with nonnegative costs has an order all of whose outcomes cost at most $r$ times every network. This is the value $\mathrm{PoS}^+=\frac43$.
\end{itemize}

\paragraph{What is proved on paper only.}
Neither Lean proof contains the statement on attainment (Proposition~\ref{prop:attained}), the reduction to one player per node (Lemma~\ref{lem:reduce}), and the bound $\frac14$ of Remark~\ref{rem:d2}.

\paragraph{Numerical checks.}
Python programs in the folder of the first proof use exact rational arithmetic. One verifies the multipliers of the linear systems. One plays both orders on random rings with up to $31$ edges and asserts, on each instance, the weakened inequalities of the case that occurs. A third one plays both orders on random rings with up to $41$ edges, follows every choice in a tie, and asserts that the better order stays within $\frac43\OPT$ in its worst outcome. These programs test finitely many instances and are not part of the proof.

\section{Limits and open questions}

The factor $\frac43$ is a bound for the better of two orders, and it is tight for the best order in the worst case over instances. It does not say how far the better of $A$ and $B$ can be from the best order on a given instance. Nothing is shown here for players with different targets on a ring, or for the multicast game on other graphs; for arbitrary graphs, an upper bound of $4$ on the myopic sequential price of stability of the multicast game is given in~\cite{src}. It would also be interesting to know what can be achieved by an authority that must fix the order without knowing the edge costs.

\section*{Use of AI}

The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{src} A.~Mamageishvili, M.~Mihal\'ak. Multicast network design game on a ring. arXiv:1507.04222 (2015).
\bibitem{journal} A.~Mamageishvili, M.~Mihal\'ak, S.~Montemezzani. Improved bounds on equilibria solutions in the network design game. \emph{International Journal of Game Theory} 47(4), 1113--1135, 2018.
\bibitem{stability} E.~Anshelevich, A.~Dasgupta, J.~Kleinberg, \'E.~Tardos, T.~Wexler, T.~Roughgarden. The price of stability for network design with fair cost allocation. In: FOCS, 295--304, 2004.
\end{thebibliography}
\end{document}